\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage{iftex}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\else
  \usepackage{fontspec,unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Poisson experiments for complete turn surveys on random squares},pdfauthor={Mark Gladden},pdfsubject={C185 / A62U6-004, private final review}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\Pois}{Poisson}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Exp}{Exp}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\N}{\mathbb N}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\calP}{\mathcal P}
\newcommand{\calU}{\mathcal U}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\word}[1]{\texttt{#1}}
\title{Poisson experiments for complete turn surveys\\on random squares}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{26 November 2026\\\small C185 / A62U6-004 --- Private final review}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
An observer records every nearest-neighbor turn comparison on the antidiagonals of a random square, at one deterministic shrinking multiplicative threshold. We characterize the resulting binary statistical experiment for two fixed atomless material laws whose lower tails are exactly linear. When $s_N\to0$, $Ns_N^2\to B\in[0,\infty)$, and all 15 labeled oriented-word coefficients of cost below four agree, the complete indexed ternary field is asymptotically equivalent to a finite product of Poisson laws. Its informative counts retain orientation, internal negative answers, and eight negative answers on each side. A common reverse kernel simulates the complete survey law with vanishing total-variation error under either candidate. The limiting Poisson means are $B^2$ times the collared-word rates; the limit gives the whole-square total variation. We exhibit distinct materials with asymptotically indistinguishable surveys and different local two-site cap coefficients. When $Ns_N\to\infty$ (in particular, if $B>0$), three consistently estimable summaries give explicit bounds on that coefficient; an iid ratio constraint characterizes when the lower moment bound is the exact-fiber infimum and strictly improves the upper bound. Separate finite results for exponential squares conditioned on robustness give uniform expected normalized site mass and deterministic winner-containment bounds. These statements concern different probability laws and do not supply a quenched law of winning paths.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize The main experiment theorem and the finite exponential endpoints have separate supplied Lean proofs. Analytic and historical evidence are distinguished in Section~\ref{sec:verification}.\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
Local comparisons can be much easier to observe than the global optimizer they help constrain. Consider a directed square whose positive vertex heights may each be reduced independently by a common relative factor. A candidate path can be tested at its favorable corner: retain its own heights and reduce every other height. Comparing its two alternatives around a single plaquette then reads only the order of two heights at one multiplicative threshold. Repeating this at every plaquette produces a complete, indexed table of local decisions. What information about the height law survives in that table?

We answer a fixed-pair version of this question. The data retain both orientations, every negative answer, and their locations. At the scale $Ns^2\to B>0$, the square contains order $s^{-4}$ sites. Patterns whose probabilities have order $s^4$ have bounded expected counts. If the more frequent connected-word coefficients agree between two specified laws, a finite collection of rare, collared ternary patterns is asymptotically sufficient for deciding between them. The limiting likelihood is a product-Poisson likelihood. The decisive assertion is the reverse direction: the same randomization simulates the whole indexed survey law under either candidate with vanishing error, without recovering any particular realized array.

This observation model has a precise connection to interval optimization, but the favorable-corner principle itself is established. Kara\c{s}an, P\i nar and Yaman characterize weak shortest paths by their favorable extreme scenario \citep[Definition 2.4 and Theorem 2.5]{KPY2003}; Masing, Lindner and Bortoletto give a modern formulation and proof \citep[Definition 3, Lemma 4 and Theorem 5]{Masing2024}. Reversing minimization to maximization yields the elementary criterion used here. It does not turn one-plaquette feasibility into global path attainability. Our statistical theorem is about the entire comparison field, with no path labels supplied.

Several ingredients also have clear predecessors. Borodin, Diaconis and Fulman reconstruct one-dependent point-process laws from consecutive correlations and prove their determinantal representation \citep[Theorem 7.1, Corollaries 7.2--7.3 and Proposition 7.4]{BDF2010}. We use the corresponding run-factorization and inclusion--exclusion principle for oriented letters. Le Cam's Poisson approximation \citep{LeCam1960} and the count and entire occurrence-indicator-process TV bounds of Arratia, Goldstein and Gordon \citep[Theorems 1--3]{AGG1989} explain why rare categories have Poisson limits. Those results already include process-level approximation. The additional task here is a common reverse kernel for all remaining ternary survey data, establishing that the selected categories retain asymptotically all information in that larger field. Conditional dependence is a separate issue: even deterministic observations of iid hidden variables can retain long conditional memory \citep[Example 1]{Douc2009}. We prove a local screening estimate by swapping two conditional replicas at safe cuts.

The second part studies a particular material functional, the local cap coefficient $C_2$. Exact ordered-integral cancellations produce different materials whose complete surveys are asymptotically indistinguishable. A nearby explicit pair has nonzero but exceptionally small limiting total variation. For that pair, a pattern with internal negative answers carries information absent from contiguous positive critical words. The example is a mathematical obstruction to exact identification, not evidence of a large practical error.

Related work handles overlapping rare-word families through clumps \citep[Theorem 1 and Section 5]{RoquainSchbath2007}, and approximates joint permutation-pattern indicators \citep[Theorems 3.6--3.7]{CraneDeSalvo2018}. Those are precedents for handling dependent detections; their observation models differ from the present ternary field. Two-way randomized comparison is also standard in asymptotic experiment theory; Brown, Carter, Low and Zhang \citep[Section 1 and Theorem 1]{BrownCarterLowZhang2004} establish a uniform nonparametric equivalence under smoothness and positivity assumptions. Here the two materials are specified in advance, and reconstruction may depend on that pair. The specific result to assess is the sufficiency of the finite observed collar alphabet for this complete field.

Partial identification remains possible. Three low-cost survey probabilities determine the first three moments of a weighted height-ratio measure once the threshold lies in the exactly linear tail. Classical principal representations of moment spaces, as formulated by Dette and Schorning \citep[Lemma 2.1]{Dette2013}, provide the appropriate relaxed extrema. We give their elementary Hermite-interpolation specialization, then impose the additional requirement that the ratio come from two iid heights. This yields an exact criterion for approaching the lower endpoint while keeping all three moments fixed, and an explicit improvement of the upper endpoint.

Appendix~\ref{app:robust} records two finite exponential robustness results in a separate model. They concern the physical array conditioned on one path surviving every permitted perturbation. Their exact balance identity and deterministic containment bound are useful constraints, but neither is a consequence of the bounded-material survey theorem. Table~\ref{tab:models} makes the distinction explicit.

\begin{table*}[t]
\centering\small
\caption{Three probability statements and the observations or events they concern. $V_N=(N+1)^2$ and $L_N=2N+1$. No row is used as a substitute for another.}\label{tab:models}
\begin{tabularx}{\textwidth}{@{}p{.18\textwidth}p{.29\textwidth}X@{}}
\toprule
Statement & Assumptions and data & Conclusion and boundary\\
\midrule
Fixed-pair whole-square experiment & Two fixed iid atomless laws on $(0,1]$; exactly linear lower tails; all 15 cost-$\le3$ oriented coefficients match; $s_N>0$, $s_N\to0$, $Ns_N^2\to B\in[0,\infty)$. One indexed $N^2$-letter table is observed. & Asymptotic two-way comparison with a finite Poisson experiment; exact limiting whole-field TV. Pair-dependent kernels. No exact finite-$N$ sufficiency or material-uniform rate.\\[3pt]
Finite robust-square balance & iid $\Exp(1)$ physical heights; $N\ge0$, $b\ge0$; condition on a common maximizing path for every $x/(1+b)\le w\le x$. & Positive conditioning probability and $\E[X_v/\sum X\mid R_b]=1/V_N$. This is expected normalized mass, not a uniform path or independent conditioned heights.\\[3pt]
Deterministic winner containment & Same exponential conditional model; a deterministic set $D\subseteq\{0,\ldots,N\}^2$. & $\PP(\Gamma\subseteq D\mid R_b)\le\min\{1,(|D|/V_N)(N+1+b)/(1+b)\}$. No environment-selected target set or quenched path law.\\
\bottomrule
\end{tabularx}
\end{table*}

\section{The survey and its finite rate data}\label{sec:model}
Let $\Lambda_N=\{0,\ldots,N\}^2$, and let $(X_v)_{v\in\Lambda_N}$ be iid with law $\mu$. For $0<s<1$, the plaquette indexed by $(i,j)\in\{0,\ldots,N-1\}^2$ records
\begin{equation}\label{eq:letters}
 Z_{i,j}=\begin{cases}
 >,& X_{i,j+1}<sX_{i+1,j},\\
 <,& X_{i+1,j}<sX_{i,j+1},\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
The symbol $>$ therefore denotes a low height on the left in increasing first-coordinate order along an antidiagonal. The two strict tests cannot both fire in this range. For the finitely many terms of a shrinking-threshold sequence that may have $s_N\ge1$, use the ordered-if convention in~\eqref{eq:letters}, giving the first branch priority; those terms do not affect any limit. Distinct antidiagonals use disjoint heights; along each one the letters are one-dependent. The data are the full indexed field $Z$, not just its nonzero sites.

For each $N$ the experiment observes one finite table at one prespecified threshold. It includes all $N^2$ letters, including finite-layer endpoints, but no heights, latent level labels, winner labels, other thresholds or accumulated earlier surveys. No joint coupling of the arrays across $N$ is needed: the limits compare the separate finite-experiment laws. Adaptive inspection of the same table remains within this observation model.

An admissible material is an atomless probability measure $\mu$ with $\mu((0,1])=1$ for which there exist $c,r>0$ such that
\begin{equation}\label{eq:linear}
 F(x):=\mu((0,x])=cx\qquad(0\le x\le r).
\end{equation}
The constants may differ between the two materials. No density or smoothness is required away from zero. Throughout the main theorem the two laws are fixed; they do not approach one another with $N$.

\subsection{Connected oriented words}
Let $w\in\{<,>\}^k$ be a nonempty word. Direct each edge of the chain $\{0,\ldots,k\}$ from the height required to be low to the height required to be high. Let $d_i(w)$ be the longest directed path starting at vertex $i$, and define
\begin{equation}\label{eq:cost}
 e(w)=\sum_{i=0}^k d_i(w),\qquad r_+(w)=|\{i:d_i(w)>0\}|.
\end{equation}
Give coordinate $z_i$ law $\mu$ when $d_i=0$, and uniform law on $(0,1]$ when $d_i>0$, independently. The leading coefficient is
\begin{equation}\label{eq:alpha}
 \alpha_\mu(w)=c^{r_+(w)}\PP\{z_i<z_j\text{ for every }i\to j
 \text{ with }d_i=d_j+1\}.
\end{equation}
Scaling a low coordinate by $s^{d_i}$ gives
\begin{equation}\label{eq:wordasymp}
 \PP_\mu(w)=s^{e(w)}\alpha_\mu(w)+o(s^{e(w)}).
\end{equation}
Edges with $d_i>d_j+1$ are slack at leading order. The coefficient is positive. There are respectively $3,4,8,17$ oriented words of costs $1,2,3,4$, and every such word has length at most eight. The cost-one words are $\word{<}$, $\word{>}$ and $\word{<>}$: cost is not word length. Thus the matching hypothesis below consists of 15 labeled coefficients, not three raw moments or a claim of algebraic independence.

For iid uniform heights on $(0,1]$, \citet[Lemma 9, Eq.~(24)]{AurzadaRaschel2026} already give the exact probability $s^{k(k+1)/2}/(k+1)!$ for a run of $k$ comparisons all pointing in one direction: set $a=0$ and $\theta=1/s$ and reverse the sequence for the other direction. This special case does not treat mixed or collared words or the reverse comparison of experiments.

Put $\mathcal E=\{\word{<<>},\word{<>>}\}$ and $\gamma_\mu=\alpha_\mu(\word{>><})/3$. For each word define its probability polynomial through degree four by
\begin{equation}\label{eq:Rword}
 R_{\mu,w}(s)=\begin{cases}
 \alpha_\mu(w)s^{e(w)}-\gamma_\mu s^4,&w\in\mathcal E,\\
 \alpha_\mu(w)s^{e(w)},&e(w)\le4,\ w\notin\mathcal E,\\
 0,&e(w)>4.
 \end{cases}
\end{equation}
For the exceptional words $e=3$. The formula means equality up to $o(s^4)$; it does not assert that every cost-four word probability is exactly a monomial. For sufficiently small $s$, the exceptional probability equals
$c^2s^3\E X^2/2-c^3s^4\E X^3/6$, with $\mbox{$\alpha_\mu(\word{>><})$}=c^3\E X^3/2$.

For a ternary word $y$, form $A_{\mu,y}(s)$ as follows. Keep its nonzero letters. At any subset of its zero positions insert either orientation, multiply the $R_{\mu,w}$ over the resulting maximal nonzero runs, and sum with sign $(-1)^{\text{number inserted}}$. Truncate at degree four. The empty product is one. Inclusion--exclusion and independence across an unselected edge give
\begin{equation}\label{eq:cellpoly}
 \PP_\mu\{Z=y\}=A_{\mu,y}(s)+o(s^4)
\end{equation}
for each fixed word. This prescription determines every rate used below from the 32 oriented coefficients.

\subsection{The informative alphabet}
Fix two materials $\mu_0,\mu_1$. List all ternary words $u$ of lengths $1$ through $8$ whose first and last letters are nonzero. For $y=0^8u0^8$, retain $u$ precisely when
\begin{align}
 [s^j]A_{\mu_v,y}&=0\quad(0\le j<4,\ v=0,1),\label{eq:alphabet1}\\
 \beta_v(u):=[s^4]A_{\mu_v,y},\quad &\beta_0(u)\ne\beta_1(u).\label{eq:alphabet2}
\end{align}
Call the resulting finite set $\calU$. Its rates are nonnegative; one rate is allowed to vanish. Count every occurrence of $0^8u0^8$ lying wholly on one antidiagonal, preserving the orientation. Denote this count by $K_N(u)$. Internal zeros are observed constraints, not gaps in the record. The alphabet and counting rule can depend on the specified pair, but not on the unknown alternative.

One low-height cluster can activate several overlapping positive words. Their marginal counts need not be asymptotically independent. The independent Poisson coordinates below are the fully specified \emph{collared ternary} categories. Extension-subset marks used to organize positive-word overlaps, and the latent levels in Section~\ref{sec:twins}, are proof devices; they add no observation to $K_N$.

\begin{figure*}[t]
\centering\includegraphics[width=.91\textwidth]{negative_island.pdf}
\caption{An informative pattern for the explicit pair in Section~\ref{sec:twins}. Each of the two positive runs has cost two, and the island contains no contiguous positive cost-four word. The full measured pattern nevertheless has a changed fourth-order probability. The zeros on both sides and inside the island are part of the data.}\label{fig:island}
\end{figure*}

\section{The whole-square binary experiment}\label{sec:main}
For probability laws write $\TV(P,Q)=\sup_A|P(A)-Q(A)|$, which is half the $\ell^1$ distance on a countable space. Let $\calP_{N,v}$ be the law of the field~\eqref{eq:letters} under $\mu_v$ at threshold $s_N$. Let
\begin{equation}\label{eq:Pi}
 \Pi_v=\bigotimes_{u\in\calU}\Pois\bigl(B^2\beta_v(u)\bigr).
\end{equation}
The exponent $B^2$ comes from square exposure: $N^2s_N^4\to B^2$.

\begin{theorem}[Fixed-pair whole-square experiment]\label{thm:main}
Suppose $\mu_0,\mu_1$ satisfy~\eqref{eq:linear}, are atomless probability laws supported in $(0,1]$, and obey
\begin{equation}\label{eq:submatch}
 \begin{gathered}
 \alpha_{\mu_0}(w)=\alpha_{\mu_1}(w)\\
 \text{for every nonempty }w\text{ with }e(w)\le3.
 \end{gathered}
\end{equation}
Let $s_N>0$, $s_N\to0$, and $Ns_N^2\to B$ for a finite $B\ge0$. Then, for $v=0,1$,
\begin{equation}\label{eq:forward}
 \TV\bigl(\Law_v(K_N),\Pi_v\bigr)\longrightarrow0.
\end{equation}
Moreover there exist Markov kernels $\mathsf R_N$ from $\N^{\calU}$ to the complete field space $\{0,<,>\}^{N^2}$, common to both alternatives, such that
\begin{align}
 \max_{v=0,1}\TV(\calP_{N,v},\mathsf R_N\Pi_v)&\longrightarrow0,\label{eq:reverse}\\
 \max_{v=0,1}\TV(\calP_{N,v},\mathsf R_N\Law_v(K_N))&\longrightarrow0.\label{eq:reversecounts}
\end{align}
Consequently
\begin{equation}\label{eq:tvlimit}
 \TV(\calP_{N,0},\calP_{N,1})\longrightarrow\TV(\Pi_0,\Pi_1).
\end{equation}
\end{theorem}

Equations~\eqref{eq:forward}--\eqref{eq:reverse} are two-way convergence of binary experiments in Le Cam distance: each experiment can be randomized into the other with a vanishing maximum TV error over $v\in\{0,1\}$. The kernel may use the pair, $N,s_N$ and the limiting experiment; it never uses $v$. The supplied proof states the reverse assertion for every error tolerance and all sufficiently large $N$; a diagonal choice gives the kernel sequence written above. This is asymptotic sufficiency of an observable statistic for a fixed pair, with no exact finite-$N$ sufficiency, effective finite-$N$ rate or uniformity over material pairs asserted. The supplied formal statement includes $B=0$, when the limiting informative counts vanish; the uninformative survey background need not be empty.

If all intensities are positive, the limiting log likelihood of alternative $0$ relative to $1$ is
\begin{equation}\label{eq:likelihood}
 \sum_{u\in\calU}\left[K(u)\log\frac{\beta_0(u)}{\beta_1(u)}
              -B^2\bigl(\beta_0(u)-\beta_1(u)\bigr)\right].
\end{equation}
Zero intensities are handled by the Poisson laws, including singular outcomes. Channels with identical rate ratios can be pooled because their conditional labels are ancillary. Under equal prior probabilities the optimal limiting error is $(1-\TV(\Pi_0,\Pi_1))/2$.

At $B>0$, a discrepancy in any leading coefficient of cost below four instead permits consistent separation: pack order $N^2$ disjoint copies of that word and compare their Bernoulli counts. The mean is order $N^2s^{e(w)}\to\infty$, and a fixed nonzero coefficient gap dominates the standard deviation. When all 32 oriented coefficients agree, the informative alphabet is empty and~\eqref{eq:tvlimit} gives zero. These observations locate the finite-information boundary without asserting that the 32 coefficients are algebraically independent.

A merely asymptotically linear tail, $F(x)/x\to c$, does not supply the subleading control used here. At cost $e<4$, the standard error of a probability estimate from order $s^{-4}$ disjoint probes is of order $s^{2+e/2}$. Uncontrolled subleading differences can exceed this scale even when the leading coefficients agree. Exact linearity controls those terms, including the two exceptional cubic corrections in~\eqref{eq:Rword}.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}
We give the analytic reconstruction argument. The separately supplied formal endpoint covers the physical field, its actual overlapping count readout, and both directions of the experiment comparison. Its native proof uses a periodic marked-block organization; the analytic organization below proves the same final statement and is not a line-by-line transcription of those modules. Section~\ref{sec:verification} records that scope.

\subsection{Run expansion and finite cost}
At each edge write the law-valued expansion using $\delta_0$ and $I_a(\delta_a-\delta_0)$ for $a\in\{<,>\}$. Selecting oriented edges factors their probability over connected runs. For a run, the necessary inequalities imply $X_i\le s^{d_i}$ at every positive-grade site. Changing variables at those sites proves~\eqref{eq:wordasymp} by dominated convergence, with tight edges retained and slack edges asymptotically automatic. Exact linearity makes every subcritical tight case a monomial. Direct integration of the two slack cases yields~\eqref{eq:Rword}.

For a run of at least nine edges, selecting alternate edges bounds its probability by $(2F(s))^{\lceil k/2\rceil}$. Together with the signed variation factor $2^{k-1}$ this gives a geometric tail of order $O(Ls^5)$ on a layer of $L$ edges. The finitely many shorter words of cost at least five have the same order. This controls discarded words and gives~\eqref{eq:cellpoly}. Under~\eqref{eq:submatch}, every fixed cell has the same coefficients below degree four under the two laws.

\subsection{Conditional screening by safe cuts}
\begin{lemma}[Averaged local screening]\label{lem:screen}
Fix either admissible material. Omit one edge, retain a buffer of 20 adjacent edges on each available side, and call its observed word $W$. Let $V$ be any collection of observations beyond that buffer. The expected TV between the conditional central-letter laws given $(V,W)$ and given $W$ is $O(s^5)$. At a physical endpoint the missing side needs no cut.
\end{lemma}
\begin{proof}
Given the same buffer word $W$, draw two independent conditional height arrays. After averaging over $W$, each replica has the original iid marginal. An edge is safe if both of its endpoint heights in both replicas exceed $s$. Since heights are at most one, both original comparisons and both crossed comparisons at a safe edge are zero.

Choose the first safe edge on each side using a fixed ordering, and swap the segment between the cuts. Unordered pairs of replica heights at each vertex are unchanged, so the selected cuts remain the same. On each event specifying the cuts the swap is an involution preserving the two-array product prior. Both buffer words are preserved, so conditioning on their common observed value leaves the same density and fixed normalizer before and after the swap. The operation exchanges the central letters while leaving the first replica's exterior survey letters unchanged. On success this identifies the corresponding joint subprobability laws. The unrestricted pair consisting of the second replica's center and the first replica's exterior is independent conditional on $W$; the failed-swap mass bounds the deviation from that factorization.

If a string of 20 edges contains no safe cut, at least ten of its 21 vertices have a low height in one of the replicas. At least five are low in the same replica. A union bound under that replica's iid marginal costs $O(F(s)^5)=O(s^5)$. Independence of the two replicas after averaging is not needed. This bounds the unsuccessful mass and proves the averaged TV estimate. For a shortened physical boundary use the complete observed side, with a cut only toward the remaining exterior.
\end{proof}
The estimate is averaged over actual buffers. It is not a uniform bound conditional on every rare prescribed word. This distinction prevents a general one-dependence assertion from being mistaken for conditional mixing.

\subsection{Independent blocks and a shared reverse channel}
Fix $m\ge41$. On each antidiagonal retain successive $m$-edge blocks separated by one omitted edge, initially retaining terminal stubs. The retained blocks use disjoint vertex sets and hence are independent. There are $n_m\sim N^2/(m+1)$ complete blocks.

To refill an omitted edge, use the conditional central-letter law under the fixed reference $\mu_0$ given its neighboring retained buffers. On a buffer of zero $\mu_0$-probability, set the replacement letter to $0$. Under $\mu_0$, Lemma~\ref{lem:screen} gives error $O(s^5)$ per refill. Under $\mu_1$, using the reference kernel adds at most twice the joint TV between the two fixed-window laws: insert the $\mu_1$ buffer marginal times the reference kernel, then use the triangle inequality and marginal contraction. This also covers reference-null buffers. The cell expansion makes the added error $O(s^4)$, with a constant depending on the pair and the fixed buffer, but not on $m$.

First compare the truly independent retained-block and stub laws. Then apply the same reference refill kernel to the comparison. In the sequential TV bound, telescope so each local error is averaged over the true observation history; the synthesized letters need not be independent. There are $O(N^2/(m+1)+N)$ omitted edges. Therefore
\begin{equation}\label{eq:refillerror}
 \limsup_{N\to\infty}\text{refill error}\le \frac{C B^2}{m+1}.
\end{equation}
Terminal stubs can then be resampled under the reference. At fixed $m$ their pairwise TV is $O_m(s^4)$ each and there are $O(N)$, so their total error vanishes. The order of limits is fixed $m$, then $N\to\infty$, then $m\to\infty$.

\subsection{Which block cells carry information?}
For a block cell whose common leading probability is $a s^j$, $a>0$, $j<4$, the probability difference is $O_m(s^4)$. Its squared Hellinger contribution is $O_m(s^{8-j})=o(s^4)$. Cells with probability $o(s^4)$ vanish after multiplication by $n_m$. Only cells with leading order four and unequal coefficients remain informative.

Record the counts of the unequal-rate rare categories and merge the other labels into one complementary category. Given the counts, assign coarse labels uniformly to the exchangeable block indices, then refill each complementary label using the fixed reference conditional law. The conditioning denominators are $1-O_m(s^4)$. For a common positive order-$j$ cell with $j<4$ the conditional squared Hellinger cost remains $O_m(s^{8-j})$; equal positive order-four rates and cells with zero fourth coefficient on both sides contribute $o(s^4)$. Thus the total per-block cost of this replacement is $o(s^4)$ at fixed $m$, and tensorization gives vanishing TV error. The multinomial rare counts converge in TV to independent Poisson variables with means $B^2\beta/(m+1)$. On incompatible count vectors use the all-complementary coarse sequence and its reference fill; TV approximation already controls their probability.

It remains to pass from arbitrary block cells to a fixed alphabet. In the fourth-degree difference of a full cell, only one changed oriented run can appear: another selected run would raise its order by at least one. The changed run has length at most eight, including a possible fourth-degree correction of a cubic word. Its signed tensor can project onto a support containing zeros. Consequently every nonempty informative support spans at most eight edges.

\subsection{Eight-zero collars and the observed count readout}
For a fixed nonempty shape $u$, put $p_k=\PP(0^ku0^k)$ and $q_s=\PP(Z\ne0)=O(s)$. Independence after leaving one edge untested gives, for $k\ge1$,
\begin{equation}\label{eq:collar}
 0\le p_k-p_{k+1}\le 2q_s p_{k-1}.
\end{equation}
The first nonzero degree through four is nondecreasing with $k$. If two consecutive finite degrees agree,~\eqref{eq:collar} forces the subsequent degree and leading coefficient to stabilize. If no coefficient through four remains, it stays absent. There are only four possible positive degrees; by collar eight both status and leading coefficient have stabilized. Asymmetric extra padding is squeezed between symmetric collars.

An interior informative shape has $m+O(1)$ placements in a complete block and the same stable rate at each. Its pooled Poisson mean tends to $B^2\beta_v(u)$ when $m$ grows after the fixed-$m$ limit in $N$. The common reverse splits each total by the uniform multinomial law on its allowed placements and then uses the block-label reconstruction. This split needs neither a nonzero total nor positive rates under both laws. There are only boundedly many marked shapes and placements near a block edge. The single-changed-run formula bounds the sum of their rate \emph{differences} independently of $m$, not their common intensities. In the reverse, add independent Poisson coordinates for these boundary cells at their fixed reference means. Coupling each such coordinate by sharing its smaller Poisson mean bounds the TV cost by the sum of the differences of the means, hence $O(1/m)$.

For either material and fixed $m$, an actual interior collar event contains the cell that also sets every other letter of that complete block to zero. Collar stability gives both the same fourth coefficient, so the difference event has probability $o(s^4)$ per placement. Distinct matched full-block cells are mutually exclusive inside a block. Summing over placements changes the vector of counts with probability $o_N(1)$ for fixed $m$. The bounded set of scan starts near each cut contributes at most $O(1/m)$ in total; the terminal stubs contribute $O_m(Ns^4)=o_N(1)$. Consequently the same-field observed counts and the pooled block counts agree under this coupling with probability $1-o_N(1)-O(1/m)$. No heights or auxiliary marks are revealed.

Combine the forward count comparison, shared reverse and \eqref{eq:refillerror}, taking $N$ large first at fixed $m$ and then $m$ large. Diagonal choice gives \eqref{eq:forward}--\eqref{eq:reverse}. The same reverse applied to the actual count law gives \eqref{eq:reversecounts} by the triangle inequality and TV contraction. Contraction in both directions proves \eqref{eq:tvlimit}.\qed

\section{Materials behind nearly identical surveys}\label{sec:twins}
\subsection{A local coefficient with a path interpretation boundary}
For independent $Y,V\sim\mu$, define
\begin{equation}\label{eq:C2}
 C_2(\mu)=c^2\E\left[V^2 f(Y/V)\one_{\{Y<V\}}\right],
\end{equation}
where
\begin{equation}\label{eq:f}
 f(r)=(1+r^2)(\pi/4-\arctan r)-(1-r^2)/2.
\end{equation}
This quantity has a direct two-site origin. In a favorable path mask, rescale two small incumbent heights by $s$ and denote them by $x,z$. Let the rival heights be $y,v$. At power $\alpha>0$ the incumbent passes when $x^\alpha+z^\alpha\ge y^\alpha+v^\alpha$. Assume the single-turn requirement $x\ge y$. Away from equality boundaries, which have zero area in the rescaled incumbent coordinates, the comparison passes every power in $(0,1]$ and first fails above one precisely on
\begin{equation}\label{eq:triangle}
 y<x<v,\qquad y+v-x<z<v.
\end{equation}
Up to cap two, its vertical loss width is
$\sqrt{y^2+v^2-x^2}-(y+v-x)$; integrating over $x$ gives $v^2f(y/v)$. The analogous all-cap coefficient is $C_\infty=c^2\Var(X)/2$. The calculation tests a two-entry comparison. It does not reduce all longer path comparisons to their extreme powers.

The statistic $C_2$ is well defined without any path-count limit. In the retained research it also appears in a ratio theorem for actual globally attainable path fractions, supported by a separate analytic relative comparison and positivity argument. That argument is not invoked in this paper. In particular the Poisson means in~\eqref{eq:Pi} scale as $B^2$, while the retained along-path loss exponent scales as $BC_2$: a square survey and a length-order-$N$ path have different exposures.

\subsection{Exact finite-degree cancellation}
The algebra behind the following construction is classical. Iterated integrals multiply by concatenation, an identity due to Chen; we use the accessible account in Hambly and Lyons \citep[Section 1.3]{HamblyLyons2010}, with the original attribution recorded separately \citep{Chen1957}. Complementary Thue--Morse words have finite-degree subsequence cancellations; Berstel, Crochemore and Pin state this as a theorem of Ochsenschlager \citep[Theorem 2.1]{BerstelCrochemorePin1989}. The application here is to full-field indistinguishability and a material functional not fixed by that truncation.

Choose an integer $K\ge1$, put $n=2K$, and choose $0<a<b<1$, $\ell=(b-a)/2^n$, and $0<\varepsilon<1$. On the $i$th interval set
\begin{equation}\label{eq:tent}
 H(a+i\ell+\ell z)=\ell(-1)^{\mathrm{popcount}(i)}\min(z,1-z),
 \quad 0\le z\le1,
\end{equation}
and set $H=0$ elsewhere. The two CDFs
\begin{equation}\label{eq:twincdf}
 F_\pm(x)=x\pm\varepsilon H(x),\qquad0\le x\le1,
\end{equation}
have positive piecewise constant densities and agree with $x$ near zero. They are fixed admissible materials with $c=1$.

For words in the two measure types $\dd x,\dd F$, integrate over ordered simplices. If complementary block signatures are $P,R$ and agree through degree $j$, their next concatenations are $PR,RP$, and
\begin{equation}\label{eq:commutator}
 PR-RP=(P-R)(R-1)-(R-1)(P-R).
\end{equation}
Their first possible difference moves up one degree. The basic blocks have the same degree-one increments. After $n$ doublings the ordered integrals agree through degree $n+1=2K+1$, including after removing a common initial tail interval.

\begin{proposition}[Growing-survey indistinguishability]\label{prop:twins}
For the materials~\eqref{eq:twincdf}, every $N\ge0$ and $0<s<a$ satisfy
\begin{equation}\label{eq:twinTV}
 \TV(\calP_{N,+},\calP_{N,-})\le
 \min\{1,2^K(N+1)^2s^{K+1}\}.
\end{equation}
For $K=4$, the choices $a=1/256$, $b=255/256$, $\varepsilon=9/10$ have $C_2(F_+)>C_2(F_-)$, while their whole-square TV tends to zero when $s\to0$ and $Ns^2\to B<\infty$. More generally, for every fixed polynomial site-budget exponent $p\ge0$, a fixed pair can be chosen with unequal $C_2$ and vanishing survey TV as $s\to0$ whenever $(N+1)^2=O(s^{-p})$. The pair may depend on $p$.
\end{proposition}
\begin{proof}
Introduce latent levels $L=j$ when $s^{j+1}<X\le s^j$. For $s<a$ their distributions agree under the two laws, with $\PP(L>0)=s$. Conditional on a positive level, the mantissa $X/s^L$ is uniform on $(s,1]$; at level zero it has the corresponding truncated material law. Equal levels force a zero letter; level gaps at least two force the orientation; gaps of one depend only on a mantissa order.

Group positive-level sites along an antidiagonal whose successive positions differ by one or two (adjacent positives, or exactly one intervening zero-level site). A group of at most $K$ positives and all zero-level neighbors that can affect its letters uses at most $2K+1$ mantissas. The matching ordered integrals couple their complete labeled ranks exactly. Different enlarged groups use disjoint sites. Failure requires $K+1$ positive-level sites with $K$ successive gaps in $\{1,2\}$. A union bound over their first sites and gap words gives~\eqref{eq:twinTV}. The coupling would still work if every level label were revealed; levels are used to prove the bound, not supplied to the actual observer.

For the cap difference set $k(y,v)=v^2f(y/v)$ for $y<v$, zero otherwise, and
$W(u)=\int_0^1[k(u,v)+k(v,u)]\dd v$, $g=W'$. The quadratic terms cancel exactly, giving
\begin{equation}\label{eq:capdiff}
 C_2(F_+)-C_2(F_-)=-2\varepsilon\int H(u)g(u)\dd u.
\end{equation}
The Thue--Morse sum is the product of $n$ positive-step finite-difference operators. Repeated integration of the fundamental theorem of calculus reduces its sign to $g^{(n)}$. In particular
\begin{equation}\label{eq:g8}
 \begin{split}
 g^{(8)}(u)&=-\frac{480P_8(u)}{u^6(1+u^2)^7}<0,\\
 P_8(u)&=u^6(126u^4-42u^2+39)\\
       &\quad+21u^4+7u^2+1.
 \end{split}
\end{equation}
The positive terms dominate because $126t^2-42t+39>0$. Since $n=8$ is even,~\eqref{eq:capdiff} is strictly positive. For general $K$, choose an interval on which $g^{(2K)}$ has one nonzero sign. Such an interval exists because $g$ is analytic on $(0,1)$ and is not a polynomial. Taking $K+1>p$ proves the final assertion.
\end{proof}

Thus no estimator using one square at the stated critical scale can consistently recover $C_2$ at every admissible material: applied to the fixed $K=4$ pair, consistency would construct a test with vanishing error, contradicting vanishing TV. This is a pointwise consistency obstruction across the whole class, not a lower bound on the practical error at each individual material. It also allows adaptive inspection of the same fixed table, but does not cover new widths or accumulating earlier surveys.

\subsection{A nonzero but small limiting experiment}
For $K=3$ in~\eqref{eq:tent}, keep $a=1/256$, $b=255/256$, $\varepsilon=9/10$. The same finite-difference argument proves its positive cap gap because, for $0<u<1$,
\begin{equation}\label{eq:g6}
 g^{(6)}(u)=-\frac{24(5u^2+1)(7u^4+1)}{u^4(1+u^2)^5}<0.
\end{equation}
The 64-block pair agrees in ordered degree through seven. Of the 32 positive-word coefficients of cost at most four, exactly three differ: the two seven-edge alternating orientations and the eight-edge alternating word with high exterior peaks. Each plus-minus difference is exactly
\begin{equation}\label{eq:delta}
 \begin{split}
 \delta&=\frac{609077108169169929}{193428131138340667952988160}\\
       &\simeq3.148854846421254\times10^{-9}.
 \end{split}
\end{equation}
These coefficients alone do not give the whole experiment. Their signed projections change 112 trimmed ternary shapes. Of these, 67 have a common positive leading coefficient below degree four and are asymptotically uninformative. The remaining 45 informative islands pool into 27 distinct likelihood-ratio channels. For example $><00><$, with eight zero letters on either side, has a fourth coefficient smaller under $F_+$ by $\delta$, although neither of its positive runs is critical (Figure~\ref{fig:island}).

At $B=1$, exact rational summation and a bounded remainder give
\begin{equation}\label{eq:numericalTV}
\begin{split}
7.043413901049\times10^{-8}
&\le\TV(\Pi_+,\Pi_-)\\
&\le7.043513282746\times10^{-8}.
\end{split}
\end{equation}
The optimal equal-prior success probability is therefore approximately $0.500000035217$. This is the whole-square limit, not finite-$N$ accuracy or a simulated estimate. The local cap difference for this pair is approximately $1.39852\times10^{-7}$, a different quantity from~\eqref{eq:delta} and~\eqref{eq:numericalTV}. The $K=4$ pair has a still smaller cap difference, approximately $4.00833\times10^{-10}$, with TV tending to zero. The strict signs follow analytically; these displayed cap magnitudes are numerical evaluations retained from the supplied research.

The accompanying standard-library code re-enumerates linear extensions, evaluates ordered integrals by rational arithmetic, enforces zero collars, and pools channels. To certify~\eqref{eq:numericalTV}, it sums configurations with total Poisson count at most four. If $\lambda$ is the larger total intensity and $v$ the vector of rate differences, the omitted contribution is bounded by
\begin{equation}\label{eq:TVtail}
 \frac{\norm{v}_1}{2}\left(\frac{\lambda^4}{4!}+\frac{\lambda^5}{5!}\right)
 <9.94\times10^{-13}.
\end{equation}
An order-24 alternating exponential expansion bounds the remaining numerical error. Appendix~\ref{app:numerical} specifies the reproducibility and evidence status.

\section{Three estimable summaries and cap bounds}\label{sec:moments}
Normalize heights by $Z=cX$, so that the lower-tail slope of $Z$ is one. For independent $Y,V\sim\Law(Z)$ define the finite measure $D$ on $[0,1]$ by
\begin{equation}\label{eq:D}
 D(h)=\E[V^2h(Y/V)\one_{\{Y<V\}}],\quad d_j=D(r^j).
\end{equation}
Then $C_2=D(f)$. The normalization $cX$ is invariant under a common height rescaling, as is the survey.

\begin{proposition}[Three consistently estimable moments]\label{prop:moments}
For each admissible material and $N\ge3$, at every threshold $0<s<1$ with $s\le r$ in~\eqref{eq:linear}, three probabilities in the observed survey determine $d_0,d_1,d_2$ exactly. For a sequence $s_N>0$, $s_N\to0$ and $Ns_N\to\infty$, estimates from disjoint packs of one square are consistent. In particular this holds when $s_N\to0$ and $Ns_N^2\to B>0$.
\end{proposition}
\begin{proof}
Let $m=\E Z$, $t=\E Z^2$, and $a=\E[V(V-Y)_+]$. A single oriented comparison has probability $sm$. Two failures aimed at the same central high site, the word $><$, have probability $s^2t$. On four consecutive raw sites $(Y',H,V',J)$, require
\begin{equation}\label{eq:fourprobe}
 H\ge sY',\qquad H<sV',\qquad J<sV'.
\end{equation}
This is an event in the observed letters: the first reverse comparison does not fire and the next two letters are $><$. Conditioning on $Y',V'$ gives probability $s^2a$. All three formulas are exact when $s$ lies in the material's linear-tail interval. Symmetry and atomlessness yield
\begin{equation}\label{eq:momentrecover}
 d_1=m^2/2,\qquad d_0=a+d_1,\qquad d_2=t-d_0.
\end{equation}
Each pattern can be packed into order $N^2$ disjoint windows. The order-two estimates have error $O_P((Ns)^{-1})$; the order-one estimate is at least as accurate in the shrinking-threshold regime. No independence between the three estimators is required.
\end{proof}
The radius $r$ is not an estimator input; for each fixed material, $s_N\to0$ ensures eventual validity of the exact formulas. The same consistency argument works under $F(x)/x\to c$ with a vanishing, not necessarily quantified, bias. It does not extend Theorem~\ref{thm:main} to that larger class. With an unknown linear-tail radius there is no claimed finite-sample coverage guarantee merely from asymptotic consistency.

\subsection{Classical bounds and the iid constraint}
Put $\bar m=d_1/d_0$, $z=d_2/d_0$. These moments are interior:
$0<\bar m<1$ and $\bar m^2<z<\bar m$. Define
\begin{gather}
 t=d_2/d_1,\qquad \ell=(d_1-d_2)/(d_0-d_1),\label{eq:nodes}\\
 U=\left(d_0-\frac{d_1^2}{d_2}\right)f(0)
       +\frac{d_1^2}{d_2}f(t),\label{eq:U}\\
 L=\frac{d_0-d_1}{1-\ell}f(\ell).
 \label{eq:L}
\end{gather}
These are the values of the two moment-matching Radau measures supported on $\{0,t\}$ and $\{\ell,1\}$, respectively. Since
\begin{equation}\label{eq:fthird}
 f'''(r)=-4/(1+r^2)^2<0,
\end{equation}
the quadratic Hermite interpolant at $0,t,t$ is above $f$, while that at $\ell,\ell,1$ is below $f$. Integrating the two quadratics gives $L\le C_2\le U$, sharp over arbitrary nonnegative measures with the given moments. This is a specialization of classical principal representations \citep{Dette2013}, not a new general moment extremality theorem. Its endpoints need not be ratios of iid heights.

\begin{theorem}[Bounds on a fixed iid material fiber]\label{thm:fiber}
Fix an interior triple $(d_0,d_1,d_2)$ realized by at least one admissible material, with $D$ defined by~\eqref{eq:D}. Among all admissible materials with exactly these three normalized moments,
\begin{equation}\label{eq:loweriff}
 \inf C_2=L\quad\Longleftrightarrow\quad
 d_1(d_0+d_2)\le2d_0d_2.
\end{equation}
When equality of the infimum holds, it is approached by atomless laws with exactly linear lower tails, not attained by such a law. If the displayed condition fails, the infimum is strictly larger than $L$. For every admissible material,
\begin{equation}\label{eq:uppercorrected}
 C_2\le U-\frac{d_1t^2(1-t)^2}{18(2+t^2)},\qquad t=d_2/d_1.
\end{equation}
The right side is an upper bound, not an asserted exact supremum. The fiber allows the material's lower-tail slope and linear-tail radius to vary. No common ceiling on the normalized height $cX$ is imposed.
\end{theorem}
\begin{proof}
Let $m=\sqrt{2d_1}=\E Z$ and size-bias the height law to $\nu(\dd z)=z\mu_Z(\dd z)/m$. For iid $A,B\sim\nu$, the ratio $R=\min(A,B)/\max(A,B)$ has law $rD(\dd r)/d_1$. In particular
\begin{equation}\label{eq:ratioidentity}
 \E\cos(u\log R)=|\E e^{iu\log A}|^2\ge0.
\end{equation}
At the relaxed lower endpoint, this tilted ratio law has mass
$p_0=(1-d_2/d_1)/(1-\ell)$ at $\ell$ and the remaining mass at one. Testing~\eqref{eq:ratioidentity} at $u=\pi/|\log\ell|$ forces $p_0\le1/2$, equivalent to~\eqref{eq:loweriff}. Compactness of the fixed-moment measures on $[0,1]$ and strict positivity of the interpolation slack away from the two nodes rule out even approximation to $L$ when $p_0>1/2$. The test $r\cos(u\log r)$ extends continuously as zero at $r=0$.

For $p_0\le1/2$, two narrow multiplicative bands, together with a small exactly linear lower tail, can be adjusted to retain all three moments at every approximation step. Appendix~\ref{app:fiber} gives the construction, including $p_0=1/2$. Its limiting two-atom ratio measure is the lower Radau measure. Actual atomless materials have positive interpolation slack, so the endpoint is an infimum.

For the upper bound, the Hermite excess is at least $r(r-t)^2/6$, by~\eqref{eq:fthird}. For three iid size-biased heights, let $x,y$ be their adjacent ordered ratios; the third is $xy$. The identity
\[
 t(1-t)=(t-xy)+y(x-t)+t(y-t)
\]
and Cauchy--Schwarz show that the sum of the squared deviations of $x,y,xy$ from $t$ is at least $t^2(1-t)^2/(2+t^2)$. By exchangeability each unordered pair has ratio law $R$, so
$\E(R-t)^2\ge t^2(1-t)^2/[3(2+t^2)]$. Integrating the Hermite excess against $D$ proves~\eqref{eq:uppercorrected}.
\end{proof}

For the uniform material, $(d_0,d_1,d_2)=(1/4,1/8,1/12)$ and
\begin{equation}\label{eq:uniformC2}
 C_2=\frac{\log2}{12}-\frac1{24}\simeq0.01609559838.
\end{equation}
The relaxed bounds are approximately $0.01325991854$ and $0.01921534934$. The iid upper correction is exactly $1/7128$, lowering the upper bound to approximately $0.01907505753$. The lower endpoint is the exact-fiber infimum, including the symmetric frontier $p_0=1/2$. Figure~\ref{fig:bounds} depicts these facts. It does not claim that the corrected upper endpoint is achievable, or that the three summaries capture all the information in the complete survey.

\begin{figure*}[t]
\centering\includegraphics[width=.91\textwidth]{moment_bounds.pdf}
\caption{Bounds for the normalized moment triple $(1/4,1/8,1/12)$. The lower Radau value is the infimum over the exact admissible iid material fiber. The explicit iid constraint reduces the upper bound by $1/7128$; its remaining sharpness is unknown. The marked uniform value is one feasible material, not an inferred unique solution.}\label{fig:bounds}
\end{figure*}

\section{Interpretation and limitations}\label{sec:discussion}
The complete turn survey has a finite pairwise information description at the cost-four boundary. Its asymptotically sufficient statistic is selected for a specified pair; it is not a universal vector of consistently estimable material parameters. Counts with bounded Poisson means are not consistent estimators of their own rates. The conclusion supplies optimal binary risk and a reverse simulation kernel for that pair.

The explicit materials separate full-field indistinguishability from equality of a finite set of scalar moments. Their coupling controls every indexed answer, including negatives, and even permits extra latent level labels in the lower-bound experiment. At the same time, their normalized $C_2$ gaps are small. A claim of order-one practical ambiguity would require a different quantitative construction and a stated normalization class.

The ratio-moment bounds answer a different question: what can be enclosed from three summaries that are consistently estimable when $Ns_N\to\infty$? Their relaxed moment extrema are classical; the iid restrictions yield the additional conclusions in Theorem~\ref{thm:fiber}. Sharpness on that moment fiber does not mean sharpness among laws sharing the full survey experiment. Nor does estimating $C_2$ identify any individual winning route.

No conclusion here exchanges a finite-$B$ limit with $B\to\infty$, supplies a uniform tail remainder over material laws, or transfers local comparison information into a quenched path law. The earlier conditioned-geodesic, tableau, polymer and entropy arguments are substantial separate branches, preserved with their dependency gates in the accompanying deferred-findings note. They are not premises of Theorem~\ref{thm:main}.

\section{Proof status and source scope}\label{sec:verification}
The manuscript separates three kinds of support. Theorem~\ref{thm:main}, including the actual overlapping scan, shared reverse kernel and whole-square TV limit, has a separate supplied Lean proof in the modern B146 package. The finite exponential statements in Theorems~\ref{thm:balance} and~\ref{thm:contain} have their own supplied proof packets. The arguments in Sections~\ref{sec:twins}--\ref{sec:moments}, including the exact-fiber assertion of Theorem~\ref{thm:fiber}, are analytic arguments presented here. Selected finite identities and derivatives have historical formal support, but that support is not a formal proof of every analytic conclusion.

The three leading packets record Lean 4.36.0 and Mathlib revision \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}. Their saved internal receipts include compiler, kernel/axiom and signature evidence at the documented scopes. We inspected statements and dependencies, compared saved Challenge/Solution signatures, and checked the supplied hash manifests. No new Lean build, formalization, Lake replay or Comparator was requested or performed for this draft. Deliberate placeholders occur in the isolated Challenge files; the Solution endpoints use the native proved declarations. Table~\ref{tab:formal} gives the precise correspondence.

The historical collation named for DRE18 records DRE17 as its covered scientific source, Lean 4.35.0-rc4, producer-recorded replay, and no local cold replay. It is used only for the finite identities explicitly mapped in the retained source packet. It is not blanket verification of the later science. The B146 replay recipe additionally refers to a separately frozen legacy capsule for reference-signature evidence; that capsule is not included in the supplied input. The source of the endpoint itself is included. None of these receipts is a publication or venue-acceptance claim.

The numerical evidence has a separate status. The rational channel computation and the TV enclosure in~\eqref{eq:numericalTV} were reproduced during the first draft and this second review using the unchanged standard-library scripts. They check the worked finite rate calculation and its numerical remainder. They do not independently prove a continuum limit. Other numerical observations from the lineage are labeled historical in the accompanying process and claim map and deferred-findings note.

References and passage locators appear at their points of use in the text and in the annotated bibliography. The general run, Poisson-approximation, signature-cancellation and moment-extremality methods are credited at their points of use. Chen's original 1957 paper, Ochsenschlager's original source and Karlin--Studden's monograph were not independently obtained; their historical roles are traced through the accessible primary discussions. The source search supports the scoped comparisons stated here, not an exhaustive priority certificate.

\clearpage\onecolumn
\appendix
\section{Finite exponential robustness: balance and containment}\label{app:robust}
This appendix uses a different material law and a different event from Theorem~\ref{thm:main}. Let $N\ge0$, let $X_v$, $v\in\Lambda_N$, be iid rate-one exponential variables, and let $\mathcal G_N$ be the northeast paths from $(0,0)$ to $(N,N)$, including both endpoints. Every path visits $L_N=2N+1$ sites. For a positive array $x$, write
\[
 H_p(x)=\sum_{v\in p}x_v,\qquad T(x)=\max_{p\in\mathcal G_N}H_p(x),\qquad S(x)=\sum_{v\in\Lambda_N}x_v.
\]
For $b\ge0$, define the robust event by its full quantifiers:
\begin{equation}\label{eq:robustevent}
 R_b=\left\{x>0:\ \exists p\in\mathcal G_N\ \forall w\in[x/(1+b),x]\ \forall q\in\mathcal G_N,
                      H_q(w)\le H_p(w)\right\}.
\end{equation}
One path must maximize every allowed array. Allowing a different path for each array would make the condition vacuous. Under the continuous product law the nominal winner is unique almost surely; the weak robust event and the corresponding disjoint strict chambers agree up to a null set of score hyperplanes. Let $Q_b=\Law(X\mid R_b)$ and denote its winner by $\Gamma$.

\begin{theorem}[Finite actual robust-square balance]\label{thm:balance}
For every $N\ge0$, $b\ge0$ and $v\in\Lambda_N$,
\begin{equation}\label{eq:balance}
 \PP(R_b)>0,\qquad \E_{Q_b}\frac{X_v}{S(X)}=\frac1{(N+1)^2}.
\end{equation}
If $Y$ is obtained by dividing the robust winner's coordinates by $1+b$, then, for every nonnegative measurable function $g$ of the other adverse (latent) coordinates, including unbounded tests, the following nonnegative integrals agree:
\begin{equation}\label{eq:latentmean}
 \E\left[X_vg(Y_{-v})\one_{R_b}\right]
   =\E\left[g(Y_{-v})\one_{R_b}\right].
\end{equation}
In particular the mean-one conditional identity is given $Y_{-v}$ under $Q_b$, not the other physical heights $X_{-v}$.
\end{theorem}
\begin{proof}
Set $a=1+b$. Given an ordinary array $y$ with unique winner $p$, multiply precisely the heights on $p$ by $a$. The resulting array $x$ belongs to the robust chamber of $p$: its adverse corner, which lowers $p$ alone, is exactly $y$. Conversely every strict robust array is recovered this way by lowering its winner. The adverse-corner criterion uses the same symmetric-difference cancellation as the classical favorable-scenario criterion \citep[Theorem 2.5]{KPY2003}; see also \citep[Lemma 4 and Theorem 5]{Masing2024}. Here the quantifier is every permitted array: lowering the candidate path and retaining all other heights minimizes each pairwise margin, since
\[
 H_p(w)-H_q(w)=\sum_{v\in p\setminus q}w_v-\sum_{v\in q\setminus p}w_v.
\]
The common path length makes the change-of-variables factor identical on all chambers. The exponential transport below is a separate probabilistic assertion.

On each chamber the Jacobian is $a^{L_N}$ and $S(x)=S(y)+bT(y)$. Consequently, for every nonnegative measurable test $h$,
\begin{equation}\label{eq:transport}
 \E[h(X)\one_{R_b}]=a^{L_N}\int_{(0,\infty)^{V_N}}
 h\bigl((y_v(1+b\one_{\{v\in\Gamma(y)\}}))_{v\in\Lambda_N}\bigr)
 e^{-S(y)-bT(y)}\dd y,
 \qquad V_N=(N+1)^2.
\end{equation}
Taking $h=1$ proves positive conditioning probability and identifies the normalized latent density.

Fix all coordinates except $y_v$. The maximum $T$ is continuous and piecewise affine, with derivative $\one_{\{v\in\Gamma(y)\}}$ away from its finitely many switch points. Integrating the derivative of $y_v e^{-y_v-bT(y)}$ over $(0,\infty)$ gives
\[
 \int y_v(1+b\one_{\{v\in\Gamma(y)\}})e^{-y_v-bT(y)}\dd y_v
   =\int e^{-y_v-bT(y)}\dd y_v.
\]
There is no interior boundary term because the integrand is continuous, and the endpoint terms vanish. Multiplication by $g(y_{-v})$ and Tonelli yield~\eqref{eq:latentmean}. In particular $\E_{Q_b}X_v=1$.

To pass to the normalized share, use homogeneity, not a ratio-of-expectations rule. Under the iid exponential law, $S(X)$ is Gamma$(V_N,1)$ and independent of the direction $X/S(X)$. The event $R_b$ is conic and depends only on that direction, so this independence and the Gamma law survive conditioning. Therefore
$\E_{Q_b}X_v=V_N\E_{Q_b}[X_v/S(X)]$, proving~\eqref{eq:balance}. The supplied formal proof obtains the same share identity by positive slice integrals and Tonelli.
\end{proof}

\begin{theorem}[Deterministic winner containment]\label{thm:contain}
Under the same assumptions, for every deterministic $D\subseteq\Lambda_N$,
\begin{equation}\label{eq:contain}
 \PP(\Gamma\subseteq D\mid R_b)
 \le\min\left\{1,\frac{|D|}{(N+1)^2}\frac{N+1+b}{1+b}\right\}.
\end{equation}
In particular, let $b_N\ge0$ for every $N$, let $c_0>0$ be fixed, suppose $b_N\ge c_0(N+1)$ eventually, and let deterministic $D_N$ satisfy $|D_N|/(N+1)^2\to0$. Then
\begin{equation}\label{eq:movingcontain}
 \PP(\Gamma\subseteq D_N\mid R_{b_N})\longrightarrow0.
\end{equation}
\end{theorem}
\begin{proof}
Each horizontal row of a positive latent array lies in a northeast path, hence $S(Y)\le(N+1)T(Y)$. After reinflation,
\begin{equation}\label{eq:massfloor}
 M:=\frac{H_\Gamma(X)}{S(X)}
   =\frac{(1+b)T(Y)}{S(Y)+bT(Y)}
   \ge\frac{1+b}{N+1+b}.
\end{equation}
On $\{\Gamma\subseteq D\}$ the mass share of $D$ is at least this lower bound. Its expected share equals $|D|/(N+1)^2$ by Theorem~\ref{thm:balance}. Markov's inequality gives~\eqref{eq:contain}. The factor $(N+1+b_N)/(1+b_N)$ is eventually at most $1+1/c_0$, proving~\eqref{eq:movingcontain}.
\end{proof}

Drawing a physical mass-proportional site after conditioning gives a uniform site marginal under $Q_b$. This statement permits a highly nonuniform realized mass profile and a strongly dependent random path. It gives neither uniform path probabilities nor a transverse-fluctuation exponent. An environment-selected set, for example the realized winner itself, is outside~\eqref{eq:contain}.

Basu, Ganguly and Sly prove delocalization of exponential LPP under the hard lower-tail event $T(X)\le(4-\delta)N$, $\delta\in(0,4)$ \citep[Theorems 1 and 1.5--1.6]{BasuGangulySly2019}. Their proof already controls passage restricted to deterministic small sets near that hard cap, then excludes concentration near deterministic continuous increasing curves. Here the event is conic and quantifies over all perturbations of one array; the bound for containing the entire winning footprint follows from a finite, explicit normalized mass-share identity. Optimality cones and loop competitors also have a developed geometric theory \citep[Theorems 1.3, 1.6 and 1.8]{AlbertsCator2021}; neither that theory nor the balance identity alone supplies a quenched conditioned path law.

\section{Exact-moment approximation at the lower cap endpoint}\label{app:fiber}
We supply the constructive part of Theorem~\ref{thm:fiber}. Work with normalized heights $Z$, whose lower-tail density is exactly one near zero. Write
\[
 m=\sqrt{2d_1},\quad U_0=1-d_2/d_1,\quad V_0=d_0/d_1-1,
 \quad \ell_0=\frac{d_1-d_2}{d_0-d_1},\quad p_0=\frac{U_0}{1-\ell_0}\le\frac12.
\]
The normalized height law must satisfy $\E_{\mu_Z} Z=m$; for two independent draws from its size-biased law $\nu$, the ratio must satisfy $\E_{\nu\otimes\nu} R=1-U_0$ and $\E_{\nu\otimes\nu} R^{-1}=1+V_0$. The identity $rD/d_1=\Law(R)$ then fixes all three original moments, not merely their ratios.

Choose $p$ in a small interval $[p_0-h,p_0]$ with $p>U_0$, and choose $\ell$ near $\bar\ell(p)=1-U_0/p\in(0,1)$. Set
$u=(1-\sqrt{1-2p})/2$, so $2u(1-u)=p$. Let $S$ have two multiplicative bands: choose base height $\ell$ with probability $u$ and one with probability $1-u$, then multiply by $e^{\epsilon W}$, where $W$ is uniform on $[-1,1]$. For small $\epsilon$ the bands are disjoint and remain away from zero.

Put $\eta=\epsilon^3$, $\tau=\eta^2/(2m)$. Give the size-biased law $\nu$ density $z/m$ on $(0,\eta)$, of mass $\tau$, and place its remaining mass at $HS$, where
\begin{equation}\label{eq:Hscale}
 H=\frac{m(1-\tau)\E(1/S)}{1-\eta}.
\end{equation}
The bulk lies above $\eta$. This choice gives $\int z^{-1}\nu(\dd z)=1/m$. Thus $\mu_Z(\dd z)=m\nu(\dd z)/z$ is a probability law, has mean $m$, and has density exactly one on $(0,\eta)$. Its support is bounded uniformly over the construction. Choosing one sufficiently large $H_0$ and setting $X=Z/H_0$, $c=H_0$, puts every approximant into the original class $X\le1$ with normalized height $cX=Z$. This explains why a fixed normalized-support restriction cannot be silently added to the theorem.

Let $R$ be the ratio of two iid draws from the constructed $\nu$, and write $U_\epsilon=1-\E R$, $V_\epsilon=\E R^{-1}-1$. Same-band pairs contribute $\E|W-W'|=k=2/3$ at first order; different-band pairs have multiplier $(\sinh\epsilon/\epsilon)^2=1+O(\epsilon^2)$. The tail changes the inverse-ratio moment by $O(\eta)$ and the ordinary ratio moment by no more. Uniformly in the parameter neighborhood,
\begin{align}
 U_\epsilon&=p(1-\ell)+(1-p)k\epsilon+O(\epsilon^2),\label{eq:Usmooth}\\
 V_\epsilon&=p(\ell^{-1}-1)+(1-p)k\epsilon+O(\epsilon^2).\label{eq:Vsmooth}
\end{align}
For example, the tail has conditional mean $2\eta/3$, inverse mean $2/\eta$ and pair mass $O(\eta^2)$, giving the stated $O(\eta)$ worst correction. The expansion~\eqref{eq:Usmooth} differentiates in $\ell$ with derivative $-p+O(\epsilon^2)$; no derivative in $p$ at $p_0=1/2$ is used.

Consequently there is a unique nearby continuous $\ell_\epsilon(p)$ solving $U_\epsilon=U_0$, with
\[
 \ell_\epsilon(p)=\bar\ell(p)+\frac{(1-p)k\epsilon}{p}+O(\epsilon^2).
\]
At $p=p_0$, substituting into~\eqref{eq:Vsmooth} gives
\[
 V_\epsilon-V_0=(1-p_0)k\epsilon(1-\ell_0^{-2})+O(\epsilon^2)<0.
\]
At $p=p_0-h$, the residual tends to a strictly positive number, because the zero-width fitted value is $pU_0/(p-U_0)$, strictly decreasing in $p$. The intermediate value theorem supplies $p_\epsilon\le p_0$ with both ratio moments exact. It follows that $p_\epsilon\to p_0$ and $\ell_\epsilon\to\ell_0$.

The limiting size-biased law has two positive atoms, so $R$ has precisely the desired masses at $\ell_0$ and one. Although each approximant is atomless, ties appear in the limit. The continuous symmetrized expression is
\[
 D(g)=\frac12\E\!\left[\max(Y,V)^2g\!\left(\frac{\min(Y,V)}{\max(Y,V)}\right)\right].
\]
It allocates half the tied product mass at ratio one. Using a strict ordered atomic integral instead would lose that mass and destroy the moment identity. Bounded support and continuity give $C_2\to L$ on the exact same three-moment fiber. This argument covers the frontier $p_0=1/2$ as well as the strict inequality case.

\section{Formal statement correspondence}\label{app:formal}
All locators below refer to the unchanged source packets inside the supplied input archive. The public wrappers are stated independently of this manuscript. The table describes their recorded verification, not a new build performed during drafting.

\begin{table}[h!]
\centering\small
\caption{Printed claims and exact supplied proof endpoints.}\label{tab:formal}
\begin{tabularx}{\textwidth}{@{}p{.20\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Printed statement & Source endpoint and exact scope\\
\midrule
Theorem~\ref{thm:main} & \nolinkurl{C185FixedPairReview.original_fixed_pair_experiment} and \nolinkurl{C185FixedPairReview.whole_square_tv_limit}, in \nolinkurl{src/Palomar/C185FixedPairSolution.lean}; direct native endpoints in \nolinkurl{C185Reverse.Experiment}. Includes physical iid law, exact-tail material structure, cost-$\le3$ matching, actual collar readout, shared reverse kernel, $B\ge0$, and full-field TV.\\[4pt]
Theorem~\ref{thm:balance}, Eq.~\eqref{eq:balance} & \nolinkurl{C185RobustSquareBalanceReview.actual_robust_square_balance}; native \nolinkurl{C185Balance.actual_conditional_mass_site_uniform}. Every finite $N\ge0$, $b\ge0$, iid $\Exp(1)$ and the literal all-perturbations robust event. Positivity is part of the endpoint.\\[4pt]
Eq.~\eqref{eq:latentmean} & \nolinkurl{C185Balance.actual_rest_latent_conditional_mean}. Nonnegative measurable tests of the adverse environment away from one site; an integral identity, not an independence assertion.\\[4pt]
Theorem~\ref{thm:contain} & \nolinkurl{C185SetContainmentReview.actual_robust_path_in_deterministic_sets}; native \nolinkurl{C185Contain.actual_deterministic_set_containment_bound} and \nolinkurl{actual_moving_small_set_delocalization}. Deterministic sets; the moving-set endpoint includes eventual $b_N\ge c_0(N+1)$ for fixed $c_0>0$.\\[4pt]
Theorem~\ref{thm:fiber}, Proposition~\ref{prop:twins} & Analytic arguments from the retained science, presented in this draft. Historical finite algebra/derivative modules support selected steps only. No claim of a separate full Lean proof of these statements.\\
\bottomrule
\end{tabularx}
\end{table}

The modern common pins are Lean 4.36.0, commit \texttt{611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9}, and Mathlib \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}. B146 records 136 distinct source elaborations across its isolated Challenge/Solution arrangement and kernel replay of the specified terminal modules. Its two intended Challenge placeholders are not Solution dependencies. The two finite deltas have their own saved cold/kernel/axiom/signature passes and included parent sources. The audited solution endpoints list only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. These are independently scoped internal records, with no combined acceptance or official Comparator implied.

The historical DOT collation records DRE17 coverage despite the DRE18 tip label, with Lean 4.35.0-rc4 and Mathlib \texttt{1f414401f69059aa7eead47b53ee40bd38455eeb}. Its two producer receipts describe 50 verification modules/79 audited theorems and 50 extension modules/88 audited theorems. Its collation state records zero local Lean runs and \texttt{NOT\_RUN} for the local cold status. The companion map preserves these stage distinctions.

\section{Finite computations and reproducibility}\label{app:numerical}
The scripts \texttt{evidence/numerical/likelihood.py} and \texttt{certify\_tv.py} in the review package are unchanged copies of the supplied DRE18 standard-library code. The former constructs the 64-block pair by exact integer interval increments, enumerates tight-inequality linear extensions, computes all 32 word coefficients, enforces the collars by inclusion--exclusion, and pools equal likelihood ratios. Its reproduced structured output agrees with the supplied \texttt{likelihood.json}. The latter reproduced the exact outward TV numerators
\[
 [7043413901049,\ 7043513282746]/10^{20}.
\]
These values are the authoritative interval in~\eqref{eq:numericalTV}. The plotting script uses only the explicit formula~\eqref{eq:f} and the exact moment-bound constants; the two figures contain no simulation or fitted parameter. Earlier sampled path frequencies, cap-gap decimal evaluations and the historical Lean logs retain their original evidence status. The sixth-derivative identity in Eq.~\eqref{eq:g6} is transferred from the retained DRE17 science. This revision clarifies threshold and observation hypotheses, and incorporates no new scientific strengthening, simulation-based asymptotic assertion, or formalization.

\section*{Contributions and disclosure}
Mark Gladden directs the AbPh research programme, defines its research and review objectives, selects the material for development, and is responsible for human approval and any eventual release. AI systems made substantive contributions to the retained mathematical exploration, derivations, code, Lean proof development, literature analysis and internal criticism. AI tools also assisted with manuscript organization, writing, typesetting and evidence checks. Internal AI reviews are not independent human peer review. This private revision does not imply that the named author has separately rederived every proof.

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000025&version=1}{Palomar registration} and \href{https://github.com/LeanPool/lean-pool/pull/1200}{merged Lean Pool PR~\#1200} cover the B146 fixed-pair whole-square experiment of Theorem~1. For two atomless iid laws with exact linear lower tails and matching low-cost word coefficients in the stated scale regime, Lean checks the Poisson limits and one reverse kernel working under both laws. The fiber and robustness-conditioned results have separate scopes.
\par

\section*{Acknowledgments and availability}
We thank the researchers cited for the mathematical results and methods on which this work builds, and the Lean and mathlib communities for the proof infrastructure. Citation implies neither participation nor endorsement. The private review package contains editable sources, figures and code, a change and claim map, deferred findings, and one exact copy of the supplied source-evidence input. Earlier manuscript versions are not needed to identify the retained science or formal scopes. No public deposit or submission is claimed.

\begingroup\footnotesize
\setlength{\bibsep}{1pt}
\bibliographystyle{plainnat}
\bibliography{references}
\endgroup
\end{document}